\documentclass[10pt,letterpaper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newcommand{\Aff}{\mathbb{A}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\mm}{\mathfrak{m}}
\newcommand{\pp}{\mathfrak{p}}
\newcommand{\UU}{\mathcal{U}}
\newcommand{\LM}{\mathcal{L}_{\mathrm{Mac}}}
\newcommand{\LG}{\mathcal{L}_{\mathrm{Mac}}^\Gamma}
\newcommand{\Lring}{\mathcal{L}_{\mathrm{ring}}}

\newcommand{\preprintlink}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\DeclareMathOperator{\RV}{RV}
\DeclareMathOperator{\rv}{rv}
\DeclareMathOperator{\res}{res}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\tp}{tp}
\DeclareMathOperator{\Th}{Th}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\gr}{gr}

\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}

\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}

\newtheorem{setup}[thm]{Setup}
\theoremstyle{remark}

\title{Power-hyperfield points and types orthogonal to the value group}
\date{}

\begin{document}

\begin{abstract}
We prove a criterion for every power-hyperfield point of an affine variety
to come from a complete type that adds no values.
For a nontrivial valuation, the existence of residue labels on finitely
many function fields detects points outside the Zariski closure of the
rational points.
On this closure, it suffices to test realizability of labels on ruled
fields of the top dimension and finitely many nonruled residue fields.
For definable types over bounded Macintyre fields, positive dimension
imposes two further conditions, maximal completeness and definability
of residue types of the corresponding arity.
For the trivial valuation the criterion uses the function fields of
integral subvarieties.
\end{abstract}

\maketitle

\section{The comparison problem}\label{sec:comparison}

Which power-hyperfield points of an affine variety come from complete
types that add no values? We also ask which come from global definable
types orthogonal to the value group. We use the comparison maps of
\cite[\S5]{CKVY26}, where the Hahn field case is treated in
\cite[Theorem~5.16 and Corollary~5.17]{CKVY26}.

Let $(K,v)$ be henselian with valuation ring $\OO_K$, maximal ideal
$\mm_K$, value group $\Gamma=vK$ and residue field $k=Kv$ of
characteristic zero. Assume that
\[
             [K^\times:(K^\times)^n]<\infty
             \qquad(n\geq 2).
\]
Here and below $vK$ denotes $v(K^\times)$ and $v(0)=\infty$.
For a valued extension $(E,w)$ we write $\Gamma_E=wE$, $k_E=Ew$
and $\res_E$ for reduction. Let $X\subseteq\Aff^N_K$ be an affine
variety, possibly reducible, with coordinate ring $K[X]$.

\begin{defn}[Power hyperfields]\label{defn:powers}
Put $\RV_K^\times=K^\times/(1+\mm_K)$ and let $\rv_n(a)$ be the
class of $a\ne0$ in $\RV_K^\times/(\RV_K^\times)^n$. The valuation
induces a map $\bar v_n$ from this quotient to $\Gamma/n\Gamma$.
For $n\geq2$ put
\[
\begin{split}
 H_n(K)&=\{0\}\sqcup
 \{(\gamma,\xi)\in\Gamma\times\RV_K^\times/(\RV_K^\times)^n
                    \mid \bar v_n(\xi)=\gamma+n\Gamma\},\\
 G_n(k)&=\{0\}\sqcup k^\times/(k^\times)^n .
\end{split}
\]
Write $\rho_n(a)=(v(a),\rv_n(a))$ for $a\ne0$, and $[r]_n$ for
the class of $r\in k^\times$. Both maps send zero to zero.
Multiplication is coordinatewise, with zero absorbing. On either set
the hypersum $x\boxplus_n y$ consists of the images of $a+b$ as
$a,b$ run through representatives of $x,y$ in the corresponding field.

For $m\mid n$ the transition maps reduce power classes modulo $m$-th
powers, leaving the value coordinate unchanged. Write $H(K)$ and
$G(k)$ for the respective inverse limits. The levelwise quotient
maps induce the canonical maps $\rho=(\rho_n)_n$ and
$\iota_k=([\,\cdot\,]_n)_n$ into these limits. We use surjectivity
only at each finite level.
A thread $z$ belongs to $x\boxplus y$ if
$z_n\in x_n\boxplus_n y_n$ for every $n$. Write $\bar v(x)$ for the
common value coordinate of a nonzero thread in $H(K)$, and
$\bar v(0)=\infty$.
\end{defn}

A morphism to either hyperfield preserves $0,1$ and products, and
sends a sum into the hypersum of the images. Thus $X(H(K))$ consists
of morphisms $K[X]\to H(K)$ extending $\rho$.

\begin{defn}[Residue labels]\label{defn:labels}
A \emph{label} on a field extension $L/k$ is a morphism
$\chi\colon L\to G(k)$ extending $\iota_k$. It is \emph{realizable}
if there are an elementary extension $k'\succcurlyeq k$ in the ring
language and a $k$-embedding $\epsilon\colon L\to k'$ such that
\[
 \chi(r)_n=[a]_n\quad\Longrightarrow\quad
             \epsilon(r)/a\in(k'^\times)^n
 \qquad(r\in L^\times,\ a\in k^\times,\ n\geq2).
\]
\end{defn}

The language $\LM$ is the ring language with predicates $P_n$ for
$n$-th powers, including zero. We use $\LG$ with the additional
ordered-group sort $\Gamma_\infty=\Gamma\cup\{\infty\}$ and the
valuation map. Both the predicates and the value group are interpretable
in the valued field. For the definable comparison we assume that $K$
is a \emph{bounded Macintyre field} in the sense of
\cite[Definition~5.1]{CKVY26}. Under our standing hypotheses the
additional requirement is quantifier elimination for the residue
field in the Macintyre language after naming constants. The
equivalence of the two finiteness conditions on power quotients
follows from \cite[Lemma~2.1(1)]{CKVY26}.

\begin{defn}[Comparison maps]\label{defn:maps}
Let $S_X^w(K)$ consist of the complete types $q=\tp(b/K)$ on $X$
with $b\in X(K^*)$, $K^*\succcurlyeq K$, and
$vK(b)=\Gamma$. For the inclusion-induced maps
$e_n\colon H_n(K)\to H_n(K^*)$, the comparison
$\Xi_K\colon S_X^w(K)\to X(H(K))$ is specified by
\begin{equation}\label{eq:comparison}
 e_n\bigl(\Xi_K(q)(f)_n\bigr)=\rho_n^{K^*}(f(b))
                   \qquad(f\in K[X],\ n\geq2).
\end{equation}
For $K$ bounded Macintyre, put $T=\Th_{\LG}(K)$. Write
$\widehat X_T(K)$ for the global $K$-definable types on $X$ all of
whose definable pushforwards to finite powers of the value sort are
realized. The second comparison is
$\Theta_K\colon\widehat X_T(K)\to X(H(K))$,
$p\mapsto\Xi_K(p|K)$.
\end{defn}

We describe the residue fields entering the criterion. A field
$L/k$ is \emph{ruled over $k$} if $L=C(T)$ for some $k\subseteq C$
and some $T$ transcendental over $C$. Maximal completeness means
that there is no proper immediate valued field extension.

\begin{setup}\label{setup:tests}
Let $Z=\overline{X(K)}^{\mathrm{Zar}}\subseteq X$ with its reduced
structure, and put $d=\dim Z$, with $d=0$ if $Z$ is empty.
Choose generators $g_1,\ldots,g_l$ of the ideal of $Z$ in $K[X]$
\cite[Tag~00FN]{Stacks}, taking $g_1=1$ if $Z$ is empty.
Put $U_j=X\cap D(g_j)$.

For each $j$ choose a constructible $k$-set $W_j$ such that
\begin{equation}\label{eq:residue-test}
 U_j(E)\ne\varnothing\quad\Longleftrightarrow\quad
 W_j(k_E)\ne\varnothing
\end{equation}
for every henselian $E/K$ with $\Gamma\preccurlyeq\Gamma_E$ as
ordered groups. Cover $W_j$ by finitely many smooth integral locally
closed $k$-strata $S_{j,i}$, each contained in a locally closed piece
of $W_j$. Proposition~\ref{prop:reduction} and
Proposition~\ref{prop:outside} give these choices.

For $d>0$ let $\mathcal E$ be the list of residue fields $K(Y)w$,
where $Y$ ranges over the $d$-dimensional components of $Z$ and $w$
ranges over extensions of $v$ to $K(Y)$ with
\[
 wK(Y)=\Gamma,\qquad
 \trdeg_k K(Y)w=d,\qquad
 K(Y)w\ \text{nonruled over }k .
\]
We count valuations by their valuation rings. This list is finite by
Proposition~\ref{prop:finite}.
\end{setup}

\begin{thm}\label{thm:main}
Assume that $\Gamma\ne0$. With the choices in Setup~\ref{setup:tests},
the map $\Xi_K$ is surjective if and only if the following conditions
hold.
\begin{enumerate}
\item[(i)] None of the fields $k(S_{j,i})$ admits a label.
\item[(ii)] If $d>0$, every label on every field $M(T)$, with $M/k$
finitely generated of transcendence degree $d-1$ and $T$ transcendental
over $M$, is realizable.
\item[(iii)] If $d>0$, every label on every field in $\mathcal E$ is
realizable.
\end{enumerate}
If $K$ is bounded Macintyre, then $\Theta_K$ is surjective if and only
if \textup{(i)}--\textup{(iii)} hold and either $d=0$, or $K$ is
maximally complete and every complete $d$-type over $k$ in the ring
language is definable over $k$.
\end{thm}

Condition~(i) tests the existence of a label. In (ii) and (iii) a
field admitting no label imposes no condition. The ordinary comparison
requires neither quantifier elimination on $k$ nor divisibility of
$\Gamma$.

\section{Valuations and residue labels}\label{sec:labels}

The value coordinate of a hyperfield point gives a valuation. We
first recover the remaining coordinates from its residue field.

For $r\in k^\times$ and a unit lift $\widetilde r$ put
$j_n([r]_n)=\rho_n(\widetilde r)$, and put $j_n(0)=0$.
For $a,b\in K^\times$ of equal value, equality of their $\rv_n$-classes
is equivalent to $\res_K(a/b)\in(k^\times)^n$. In fact, a witness
to an $n$-th power in $\RV_K^\times$ for $a/b$ has value zero, and
a lift of a residue root gives the converse modulo $1+\mm_K$.
Thus $j_n$ is multiplicative and injective, with image zero together
with the value-zero classes. It commutes with reduction of power
classes. Also $\rho_n$ is onto. Given $(\gamma,\xi)$, choose $a$
representing $\xi$ and $b$ with $nv(b)=v(a)-\gamma$. Then
$\rho_n(a/b^n)=(\gamma,\xi)$.

\begin{lem}[Normalization]\label{lem:normalization}
Let $(E,w)/K$ have $wE=\Gamma$. Labels on $Ew$ correspond bijectively
to morphisms $\psi\colon E\to H(K)$ over $\rho$ with
$\bar v\circ\psi=w$. The morphism associated to $\chi$ sends zero
to zero and satisfies
\begin{equation}\label{eq:normalization}
 \psi^\chi(e)_n=\rho_n(c)\,
   j_n\bigl(\chi(\res_E(e/c))_n\bigr),
 \qquad e\ne0,\quad c\in K^\times,\quad v(c)=w(e).
\end{equation}
\end{lem}

\begin{proof}
Replacing $c$ by $cu$ for a unit $u\in K$ multiplies the first
factor by $j_n([\res_K u]_n)$ and the second by its inverse.
Compatibility under reduction gives a thread of value $w(e)$.
Using $cc'$ to normalize $ee'$ proves multiplicativity, and taking
$c=e$ on $K^\times$ gives the restriction to $K$.

Fix a level $n$. Multiplication by a nonzero class carries a hypersum
onto the hypersum of the products, by multiplying representatives
and then dividing them back. For two distinct values the hypersum
consists of the class of smaller value, since $1+\mm_K$ maps to $1$.
For units the value-zero outputs of a hypersum correspond via $j_n$
exactly to the nonzero outputs of the residue hypersum, by reduction
and lifting of representatives. Finally, if $x=\rho_n(a)\ne0$, then
$x\boxplus_n\rho_n(-1)x$ contains zero and every class of greater
value. For such a class $\rho_n(b)$ use $a+(-a+b)=b$ and
$\rho_n(-a+b)=\rho_n(-a)$.

Consider two nonzero summands in $E$. At different values the
normalized residue of the smaller term is unchanged by addition.
At equal values normalize both by the same $c$, obtaining residues
$r,r'$. If $r+r'\ne0$, the label of their sum belongs to the residue
hypersum, so the unit calculation and multiplication by $\rho_n(c)$
give the required inclusion. If $r+r'=0$, the two images are opposite
and the sum is zero or has greater value. The cancellation calculation
applies in either case. A zero summand leaves the other image unchanged.

Conversely, for $r\in(Ew)^\times$ choose a unit lift $e$ and define
$\chi(r)_n=j_n^{-1}(\psi(e)_n)$. Two lifts differ by an element of
positive value or by zero, so the unequal-value rule gives independence
of the lift. Set $\chi(0)=0$. Products of lifts and compatibility of
$j_n$ give a multiplicative thread extending $\iota_k$. If $r,r'$
and $r+r'$ are nonzero, the sum of unit lifts is a unit, so the
value-zero calculation gives the residue hypersum inclusion.
Opposite residues have opposite images, and zero summands give the
inclusion directly. Applying multiplicativity to $e=c(e/c)$ recovers
\eqref{eq:normalization}, which also gives uniqueness.
\end{proof}

For $\phi\in X(H(K))$, the kernel $\pp_\phi$ is prime since
$0\boxplus0=\{0\}$ and nonzero threads are invertible. If $f-f'$
belongs to the kernel, then $\phi(f)=\phi(f')$ by the rule for
addition of zero. Thus $\phi$ induces a morphism
\[
 \widehat\phi\colon F_\phi=\Frac(K[X]/\pp_\phi)\longrightarrow H(K),
 \qquad f/g\longmapsto\phi(f)\phi(g)^{-1}.
\]
Cross multiplication gives independence of representatives, and
a common denominator gives the hypersum inclusion. The inequality
for the values of representatives of a sum makes
$w_\phi=\bar v\circ\widehat\phi$ a valuation extending $v$ with
value group $\Gamma$. Write $k_\phi=F_\phi w_\phi$ and let
$\chi_\phi$ be its label from Lemma~\ref{lem:normalization}.
Conversely an integral closed $V\subseteq X$, an extension $w$ of
$v$ to $K(V)$ with $wK(V)=\Gamma$, and a label on $K(V)w$ give a point
by composing $K[X]\to K(V)$ with \eqref{eq:normalization}. Its kernel
is the ideal of $V$ and its valuation and label are the prescribed ones.

We use henselizations inside henselian extensions. They are immediate
and algebraic, and their embeddings over the original valued field
are unique \cite[Theorems~5.2.2 and~5.2.5]{EP05}.
Algebraic extensions of henselian fields are henselian
\cite[\S2.1]{Kuh14}. In residue characteristic zero every henselian
field is tame and defectless
\cite[Theorem~1.2 and Lemma~3.1]{Kuh14}. In particular, for a finite
extension $B/A$ of such a field,
\begin{equation}\label{eq:ostrowski}
              [B:A]=(\Gamma_B:\Gamma_A)[k_B:k_A]
\end{equation}
by \cite[(10)]{Kuh14}. A henselian immediate algebraic extension
of a valued field of residue characteristic zero is therefore its
henselization. Indeed, it contains the henselization, over which
every finite intermediate extension has degree one by
\eqref{eq:ostrowski}.

\begin{lem}[Lifting residue fields]\label{lem:lifting}
Let $A$ be henselian of residue characteristic zero. Every field
extension $\ell/k_A$ is the residue field of a henselian extension
$B/A$ with $\Gamma_B=\Gamma_A$, under an identification over $k_A$.
For algebraic $\ell/k_A$ one can take $B/A$ algebraic.
If $\ell\subseteq k_C$ for a henselian $C/A$, one can take $B$
inside $C$ inducing this inclusion. In the latter case, if
$\ell=k_C$ and $\Gamma_A\preccurlyeq\Gamma_C$, then $B\preccurlyeq C$.
\end{lem}

\begin{proof}
Choose a transcendence basis $(t_i)$ of $\ell/k_A$. Give $A(T_i)$
the Gauss valuation, taking the minimum of the coefficient values
on polynomials. Dividing two polynomials by coefficients of least
value gives nonzero reductions whose product is nonzero. This proves
multiplicativity, and the triangle inequality holds coefficientwise.
Reducing quotients of equal value gives precisely the rational
function field $k_A(\overline T_i)$, with the $\overline T_i$
algebraically independent. Identify them with the $t_i$. Inside $C$
choose lifts of the $t_i$ instead. Reduction after the same division
shows that their valuation is the Gauss valuation. Take the
henselization, which leaves both invariants unchanged.

It remains to enlarge the residue field algebraically. Inside an
algebraic closure of this henselization choose a maximal algebraic
extension with unchanged group and a compatible residue embedding
into $\ell$. Unions of chains give upper bounds. For the construction
inside $C$ use algebraic subextensions in $C$ whose residues lie in
$\ell$. If a residue $\beta$ is missing, lift its monic minimal
polynomial over the current residue field to a monic polynomial $g$
over the valuation ring. It is irreducible, since monic factors
would be integral by multiplicativity of the Gauss valuation and
would factor the reduction. A root $b$ is integral and its residue
has degree $\deg g$. Inside $C$ choose the root with residue $\beta$
by Hensel's lemma \cite[Theorem~4.1.3(4)]{EP05}, using separability.
In the abstract construction extend the residue embedding by sending
$\bar b$ to $\beta$. In both cases \eqref{eq:ostrowski} gives unchanged
group and residue field exactly the extension generated by $\bar b$.
This contradicts maximality.

For the last assertion $B$ and $C$ are tame, their residue fields
agree and $\Gamma_B\preccurlyeq\Gamma_C$. Apply
\cite[Theorem~1.4]{Kuh14}.
\end{proof}

\begin{prop}[Realization of a point]\label{prop:realization}
The comparison \eqref{eq:comparison} is well defined. A point
$\phi\in X(H(K))$ belongs to $\im\Xi_K$ if and only if
$\chi_\phi$ is realizable.
\end{prop}

\begin{proof}
By \cite[Lemma~2.1(1)]{CKVY26}, in $K$ and its elementary extensions
the quotient by $n$-th powers agrees with that of $\RV^\times$.
A finite list of representatives for $K^\times/(K^\times)^n$
remains a complete list without repetitions in $K^*$ by elementarity.
Moreover $\Gamma\preccurlyeq\Gamma_{K^*}$, so
$\Gamma\cap n\Gamma_{K^*}=n\Gamma$. Consequently $e_n$ is injective
with image zero together with the classes of value in $\Gamma$.
The injection $j_n$ shows that $G_n(k)$ is finite. Since
$k\preccurlyeq k_{K^*}$, the map $G_n(k)\to G_n(k_{K^*})$ is likewise
bijective and commutes with the maps $j_n$.

For $q=\tp(b/K)\in S_X^w(K)$ the unique preimages in
\eqref{eq:comparison} form threads. For $a\in K^\times$ the test
for $\rho_n^{K^*}(y)=e_n(\rho_n(a))$ is
$v(y)=v(a)$ and $P_n(y/a)$. The zero class is tested by $y=0$.
Thus the threads depend only on $q$. They preserve products and
constants. At each level, existence of representatives of two
specified classes whose sum has a third specified class is an
existential formula with parameters in $K$. Its witnesses
$f(b),g(b)$ in $K^*$ give witnesses in $K$ by elementarity.
This proves the hypersum inclusion.

If $\phi=\Xi_K(q)$, evaluation identifies the valued field
$(F_\phi,w_\phi)$ with $K(b)$ inside $K^*$. For a unit $f(b)/g(b)$,
taking the quotient in \eqref{eq:comparison} and using injectivity
of $j_n$ shows that its residue in $k_{K^*}$ has the class prescribed
by $\chi_\phi$ at every level. The residue inclusion realizes the
label.

Conversely, let $\epsilon\colon k_\phi\to k'$ realize $\chi_\phi$.
Apply Lemma~\ref{lem:lifting} to the henselization of $F_\phi$ and
the extension $k'/\epsilon(k_\phi)$. We obtain a henselian $E$
of group $\Gamma$ with residue field $k'$ inducing $\epsilon$.
Since $k\preccurlyeq k'$ and the groups agree,
\cite[Theorems~1.2 and~1.4]{Kuh14} give $K\preccurlyeq E$.
Let $b\in X(E)$ be the image of the coordinate tuple in $F_\phi$.
For $f\notin\pp_\phi$ normalize $f$ by $c\in K^\times$ of value
$w_\phi(f)$. The residue of $f(b)/c$ is
$\epsilon(\res_{F_\phi}(f/c))$. Its power classes are the prescribed
ones, so \eqref{eq:normalization} gives \eqref{eq:comparison}.
Elements of the kernel vanish at $b$. Hence
$\Xi_K(\tp(b/K))=\phi$.
\end{proof}

\section{Points outside the rational closure}\label{sec:outside}

We reduce the existence of a point on a locally closed set to the
existence of a label on one of finitely many residue function fields.
For this reduction use the two-sorted language of rings on the field
and residue field, with a predicate for the valuation ring and a
residue map extended by zero outside it. Name the field elements
of $K$.

\begin{prop}[Existential residue reduction]\label{prop:reduction}
For every existential formula $\sigma(y)$ in this language with
free variables in the residue sort, there is an existential
$\Lring(k)$-formula $\theta(y)$ such that
\[
           E\models\sigma(r)\quad\Longleftrightarrow\quad
           k_E\models\theta(r)
\]
for every henselian $E/K$ with $\Gamma\preccurlyeq\Gamma_E$ and
$r\in k_E^{|y|}$. In particular, for
$U=V(f_1,\ldots,f_s)\cap D(g)\subseteq\Aff^N_K$ there is a
constructible $k$-set $W_U$ satisfying \eqref{eq:residue-test}
with $U,W_U$ in place of $U_j,W_j$.
\end{prop}

\begin{proof}
The indicated class of extensions is elementary. Use the valued
field diagram of $K$, the axioms identifying the residue sort with
$\OO/\mm$, and the simple-root scheme for henselianity
\cite[Theorem~4.1.3(4)]{EP05}. Add the elementary diagram of $\Gamma$
in the interpreted ordered group, representing its elements by
values of constants from $K^\times$. The group is interpreted as
the quotient of the multiplicative group by the units, with order
given by divisibility in the valuation ring. Constants from $k$
are residues of fixed lifts in $\OO_K$.

We first prove upward transfer along residue embeddings. Let $B/K$
be henselian with $\Gamma_B=\Gamma$, let $C/K$ be henselian, and
let $\tau\colon k_B\to k_C$ be a $k$-embedding. First omit the
names for $K$. In the resulting countable language with the
interpreted residue sort, take a $|B|^+$-saturated elementary
extension $C^*$ of $C$ \cite[Theorem~4.3.12]{Mar02}.
Restore the names for $K$ in $C$ and $C^*$. A type over a
parameter set $A$ in the expanded language is a type over
$A\cup K$ in the countable language. Since $|K|\leq |B|$,
we have $|A\cup K|<|B|^+$ whenever $|A|<|B|^+$. Thus $C^*$
remains $|B|^+$-saturated in the expanded language.
The fields $B,C^*$ are tame and the common subfield $K$ is defectless.
The quotient $\Gamma_B/\Gamma$ is torsion-free and $k_B/k$ is
separable. The relative embedding property
\cite[\S6 and Theorem~7.1]{Kuh14}, applied to the inclusion
$\Gamma_B\to\Gamma_{C^*}$ and the composite
$k_B\xrightarrow{\tau}k_C\to k_{C^*}$, gives a valued field embedding
$B\to C^*$ over $K$ inducing these maps. It respects the total
residue map, including its value zero outside the valuation ring.
An existential formula true at $r$ in $B$ therefore holds at
$\tau(r)$ in $C^*$ and hence in $C$.

For $E$ in the stated class, Lemma~\ref{lem:lifting} gives a
henselian $B\subseteq E$ over $K$ with $\Gamma_B=\Gamma$,
$k_B=k_E$ and $B\preccurlyeq E$. Elementarity also holds on the
interpreted residue sort. Thus truth of $\sigma(r)$ transfers from
$E$ to any member of the class along any $k$-embedding of residue
fields. In particular it depends only on $(k_E,r)$.
Every extension of $k$ occurs as such a residue field by
Lemma~\ref{lem:lifting}.

For completeness, fix $E,r$ with $E\models\sigma(r)$. Name the
elements of $k_E$ and take its atomic and negated atomic ring
diagram over $k$, identifying the entries of $r$ with new constants
$y$. Together with the theory of the class this diagram implies
$\sigma(y)$, since any model of the diagram induces a residue
embedding carrying $r$ to $y$. By compactness
\cite[Theorem~2.1.4]{Mar02}, a finite conjunction from the diagram
suffices. Existentially quantifying its extra
constants gives a residue formula $\theta_{E,r}(y)$ true of $r$
which implies $\sigma(y)$ throughout the class. Every realization
of $\sigma$ satisfies one of these formulas. A second application
of compactness gives a finite subcover, whose disjunction is
existential. For an empty cover take $0=1$.

Writing the resulting formula as $\exists z\,\eta(y,z)$ in
disjunctive normal form gives a constructible subset of affine space
over $k$. Within each disjunct combine inequations by multiplying
their left sides. Apply this to the sentence asserting the existence
of a common zero of the $f_i$ with $g\ne0$ to obtain $W_U$.
\end{proof}

The following property of the residue hypersums allows a label to
pass from a point of a smooth stratum to its generic point.

\begin{lem}[Extension of labels]\label{lem:spreading}
Let $R$ be a regular local ring containing $k$, with residue field
$\kappa$ and fraction field $F$. A label on $\kappa$ gives a label
on $F$ agreeing on units of $R$ with the label of their residues.
In particular, every label on $L/k$ extends to
$L(U_1,\ldots,U_q)$ for algebraically independent $U_i$.
\end{lem}

\begin{proof}
Fix $n$ and put $H=(k^\times)^n$. We claim that $H-H=k$.
For $c\in k^\times$ color $k$ by $\{0\}$ and the finitely many
cosets of $H$. The matrix $(1,-1,-c)$ satisfies the columns
condition, since the first two columns sum to zero and the third
lies in the span of the first. As $k$ is an infinite domain,
\cite[Definitions~0.1 and~1.1 and Theorem~A]{BK18} gives a nonzero
monochromatic solution to $x-y-cz=0$. All three entries lie in
one nonzero coset, so $c=x/z-y/z\in H-H$. Also $0=1-1$.
For $\alpha=[a]_n,\ \beta=[b]_n$ nonzero, writing
$b/a=u'-u$ with $u,u'\in H$ gives $au+b=au'$. It follows that
\begin{equation}\label{eq:cosets}
 \alpha\in\alpha\boxplus_n\beta,\qquad
 \alpha\boxplus_n([-1]_n\alpha)=G_n(k),
\end{equation}
where the second assertion uses $a(H-H)=k$.

Let $\mm$ be the maximal ideal of $R$. By
\cite[Corollaries~10.19--10.20 and Theorem~11.22]{AM69}, a nonzero
element has finite $\mm$-adic order and a regular system of parameters
identifies $\gr_{\mm}R$ with $\kappa[T_1,\ldots,T_e]$.
For $f\in R\setminus\{0\}$ let $\nu(f)$ and $c(f)$ be the least
exponent and its coefficient in the initial form of $f$, ordering
exponents by total degree and then lexicographically.
The graded ring is a domain, so initial forms multiply. The order
on exponents is translation invariant, and only the pair of least
exponents contributes to their sum in a product. Hence $\nu$ is
additive on products and $c$ is multiplicative. Extend them to
$F^\times$ by differences and quotients.

For a nonzero sum with $\nu(f)<\nu(g)$ the least term of $f$ survives.
For equal exponents the coefficient is $c(f)+c(g)$ if this is
nonzero. If it vanishes, the exponent increases, either within the
same homogeneous part or in higher degree. These assertions follow
by adding the classes in the first nonzero graded piece and hold
for fractions after taking a common denominator.

Given a label $\chi$ on $\kappa$, send $f\ne0$ to $\chi(c(f))$
and zero to zero. This preserves products and agrees with $\chi$
on residues of units. At unequal exponents the first inclusion in
\eqref{eq:cosets} gives the hypersum condition. At equal exponents
without cancellation it follows from the condition on $\chi$.
Cancellation gives opposite classes, so the second equality in
\eqref{eq:cosets} allows every output, including zero. This proves
the assertion. Apply it to $L[U_1,\ldots,U_q]_{(U_1,\ldots,U_q)}$
for the last statement.
\end{proof}

For a locally closed $U=V(f_1,\ldots,f_s)\cap D(g)$, a point of
$U(H(K))$ is a morphism from the polynomial ring over $\rho$ killing
the $f_i$ and nonzero on $g$.

\begin{prop}[The test outside the closure]\label{prop:outside}
Every $W_U$ from Proposition~\ref{prop:reduction} admits a finite
cover by smooth integral locally closed strata $S_i$, each contained
in a locally closed piece of $W_U$. For any such cover,
\[
 \begin{split}
 U(H(K))\ne\varnothing
   &\quad\Longleftrightarrow\quad
       k(S_i)\text{ admits a label for some }i,\\
 U(K)\ne\varnothing
   &\quad\Longleftrightarrow\quad
       S_i(k)\ne\varnothing\text{ for some }i .
 \end{split}
\]
In Setup~\ref{setup:tests} no $S_{j,i}$ has a $k$-point.
Condition~\textup{(i)} of Theorem~\ref{thm:main} holds exactly when
every hyperfield point kills the ideal of $Z$. Every point of
$\im\Xi_K$ kills this ideal.
\end{prop}

\begin{proof}
Give each locally closed piece its reduced structure. On each
irreducible component remove the other components and take a dense
smooth open subset, using perfection of $k$ and
\cite[Tags~020I and~056V]{Stacks}. The remaining closed subset
of the piece has smaller dimension. Induction gives the required
cover of all scheme points.

Let $\phi\in U(H(K))$ and take the henselization of $F_\phi$ with
the valuation defined in Section~\ref{sec:labels}, using the
polynomial ring as coordinate ring. Its coordinate tuple belongs
to $U$, and its residue field is $k_\phi$. Hence $W_U(k_\phi)$
contains a point by Proposition~\ref{prop:reduction}. Its image
$\xi$ as a scheme point lies on some $S_i$, with
$\kappa(\xi)\subseteq k_\phi$. Restrict $\chi_\phi$ to $\kappa(\xi)$.
The local ring $\OO_{S_i,\xi}$ is regular
\cite[Tag~056S]{Stacks} and has fraction field $k(S_i)$.
Lemma~\ref{lem:spreading} gives a label on $k(S_i)$.

Conversely, the generic point of $S_i$ gives a point of
$W_U(k(S_i))$. Lift $k(S_i)$ to a henselian $E/K$ of group $\Gamma$
by Lemma~\ref{lem:lifting}. Proposition~\ref{prop:reduction} gives
$b\in U(E)$. Composing evaluation at $b$ with
\eqref{eq:normalization} for a label on $k(S_i)$ gives the required
hyperfield point. The rational point assertion follows by taking
$E=K$ in the residue reduction.

A point fails to kill the ideal of $Z$ exactly when it belongs to
some $U_j(H(K))$. Since $U_j(K)$ is empty, the first two assertions
give the claims concerning the strata. Finally, the sentence that
every point of $X$ satisfies all the equations $g_j=0$ holds in
$K$ and hence in every elementary extension. Apply
\eqref{eq:comparison}.
\end{proof}

\section{Finiteness of the nonruled residues}\label{sec:finite}

We prove the finiteness assertion needed in Setup~\ref{setup:tests}
for arbitrary base valuations of residue characteristic zero.

\begin{prop}\label{prop:finite}
Let $(K,v)$ be a valued field with $\operatorname{char}Kv=0$,
without a henselianity or power-index assumption. Let $F/K$ be
finitely generated of transcendence degree $d\geq1$. Only finitely
many valuation rings of $F$ extending $\OO_K$ have value group
$\Gamma$, residue transcendence degree $d$ over $k$, and nonruled
residue field over $k$.
\end{prop}

\begin{proof}
We use two facts about valued function fields. If $t_1,\ldots,t_s$
are units with algebraically independent residues over $k$ and the
values of $x_1,\ldots,x_r$ are $\mathbb Z$-independent modulo
$\Gamma$, then
\begin{equation}\label{eq:independence}
 w\left(\sum_{\alpha,\beta}a_{\alpha\beta}t^\alpha x^\beta\right)
   =\min_{a_{\alpha\beta}\ne0}
       \bigl(v(a_{\alpha\beta})+\beta\cdot w(x)\bigr).
\end{equation}
For each fixed $\beta$, division by a coefficient of least value
gives a nonzero reduction at $\bar t$. The resulting terms for
distinct $\beta$ have distinct values. Thus $t,x$ are algebraically
independent, $wK(t,x)=\Gamma+\sum_j\mathbb Z w(x_j)$ and
$K(t,x)w=k(\bar t)$. For the last equality a quotient of value zero
has the same minimizing $\beta$ in numerator and denominator, so
the $x^\beta$ cancel upon reduction. In particular
\[
 \trdeg_k Fw+
 \dim_{\mathbb Q}\bigl(\mathbb Q\otimes_{\mathbb Z}(wF/\Gamma)\bigr)
 \leq d .
\]
This is the valuation inequality of \cite[(6)]{Kuh14}.
We also use Ohm's ruled residue theorem \cite{Ohm83}, in the
formulation of \cite[Theorem~3.4]{BGM23}. If $z$ is transcendental
over $M$ and $M(z)w/Mw$ is transcendental, then
$M(z)w=C(T)$ for the relative algebraic closure $C$ of $Mw$ in
$M(z)w$ and some $T$ transcendental over $C$.

Suppose that the stated set of valuation rings is infinite. Choose
pairwise distinct members with valuations $w_i$ normalized to take
values in $\Gamma$ and restrict to $v$ on $K$. Let $H_i$ be the
henselization of $(F,w_i)$. Thus $w_iH_i=\Gamma$ and
$H_iw_i=Fw_i$. By Zorn's lemma, extend the cofinite filter on the
positive integers to an ultrafilter $\UU$. It contains no finite
set, so it is nonprincipal. The valued ultraproduct $H=\prod_{\UU}H_i$ is henselian
by the simple-root scheme \cite[Theorem~4.1.3(4)]{EP05} and
\L o\'s's theorem \cite[Exercises~2.5.18(f) and~2.5.19(d)]{Mar02}.
Its valuation takes $[a_i]$ to $[w_i(a_i)]$ in the ultrapower
of $\Gamma$ for nonzero
elements. Restrict it to the diagonal copy of $F$ and call the
restriction $w$. It extends $v$, and $wF/\Gamma$ is torsion-free.
In fact, if $n[\gamma_i]=\delta\in\Gamma$ for $n>0$, then
$n\gamma_i=\delta$ almost everywhere. Such an equation has at most
one solution in $\Gamma$, so $[\gamma_i]$ is diagonal. Let $D$ be
the henselization of $(F,w)$ inside $H$.

We record the descent argument used below. Let $K\subseteq N_i
\subseteq H_i$, and let $Q_i$ be the henselization of $N_i$ in
$H_i$. Assume that $E\subseteq D$ lies in $\prod_{\UU}N_i$ and
that $D/E$ is immediate algebraic. Then $D$ is the henselization
of $E$ by \eqref{eq:ostrowski}. Since $\prod_{\UU}Q_i$ is henselian,
uniqueness of the embedding of the henselization gives
$D\subseteq\prod_{\UU}Q_i$. Each member of a finite generating
tuple of $F/K$ therefore belongs to $Q_i$ for almost all $i$.
Intersecting these finitely many sets of indices gives
\begin{equation}\label{eq:descent}
        F\subseteq Q_i,\qquad Fw_i=N_iw_i
                    \quad\text{for almost all }i .
\end{equation}
The residue equality uses the immediacy of $Q_i/N_i$ and $H_i/F$.

Let $s=\trdeg_k Fw$ and let $r$ be the rational rank of $wF/\Gamma$.
Choose $t$ lifting a transcendence basis of $Fw/k$ and $x$ with
values forming a rational basis modulo $\Gamma$, as in
\eqref{eq:independence}. We have $s+r\leq d$.

\medskip
\noindent\textbf{Case 1.} Assume that $s+r<d$.
Extend $t,x$ to a transcendence basis by $y_1,\ldots,y_q$, with
$q=d-s-r$. Put $z=y_q$ and
$M=K(t,x,y_1,\ldots,y_{q-1})$. Then $F/M(z)$ is algebraic,
$Dw/Mw$ is algebraic and $wD/wM$ is torsion. Let $B$ be the
relative algebraic closure of $M$ in $D$.

We claim that $D/B$ is immediate. For $\beta\in Dw$ lift its monic
minimal polynomial over $Mw$ to $\OO_M[Y]$. Its residue root
$\beta$ is simple, so Hensel's lemma in $D$
\cite[Theorem~4.1.3(4)]{EP05} supplies a root in $B$ with residue
$\beta$. Thus $Bw=Dw$. For $a\in D^\times$ choose
$n>0$ and $u\in M^\times$ with $w(u)=nw(a)$. Take a unit $b\in B$
with residue $\res_D(a^n/u)$. The element $a^n/(ub)$ belongs to
$1+\mm_D$, so by \cite[Theorem~4.1.3(4)]{EP05} it has an $n$-th
root $h$ of residue $1$. Now
$(a/h)^n=ub$, whence $a/h\in B$ and $w(a/h)=w(a)$. This proves
$wB=wD$.

It follows that $D/B(z)$ is immediate algebraic. Let $B_i$ be the
relative algebraic closure of $M$ in $H_i$. For $b=[b_i]\in B$,
a nonzero polynomial over the diagonal field $M$ annihilating $b$
annihilates $b_i$ almost everywhere. Thus
$B(z)\subseteq\prod_{\UU}B_i(z)$. Apply \eqref{eq:descent} with
$N_i=B_i(z)$. Since $B_i/M$ is algebraic, $z$ is transcendental
over $B_i$ and $\trdeg_k B_iw_i\leq d-1$. Here we use
\eqref{eq:independence} and the fact that algebraic extensions
induce algebraic residue extensions, by the fundamental inequality
\cite[Theorem~3.3.4]{EP05}. But $B_i(z)w_i=Fw_i$ has transcendence
degree $d$ almost everywhere. Ohm's theorem \cite{Ohm83} makes
these residues ruled, a contradiction.

\medskip
\noindent\textbf{Cases 2 and 3.} Assume that $s+r=d$.
Then $F/K(t,x)$ is finite. By \eqref{eq:independence} and the
fundamental inequality, $\Gamma+\sum_j\mathbb Z w(x_j)$ has finite
index in $wF$. Hence $wF/\Gamma$ is finitely generated and
torsion-free. Choose new $x_j\in F^\times$ whose values give a
$\mathbb Z$-basis of this quotient. Applying
\eqref{eq:independence} again to $N=K(t,x)$ gives
\[
            wN=wF,\qquad Nw=k(\bar t),\qquad [F:N]<\infty .
\]
The extension $Fw/k(\bar t)$ is finite separable. Choose a primitive
element $\beta$ by \cite[Tag~030N]{Stacks} and lift its monic minimal
polynomial to $g\in K(t)[Y]$ by writing each coefficient as a quotient of
polynomials in $\bar t$ over $k$ and lifting numerator and denominator
coefficientwise to $\OO_K[t]$. Each denominator has value zero.
Hensel's lemma \cite[Theorem~4.1.3(4)]{EP05} gives $b\in\OO_D$
with $g(b)=0$, $\bar b=\beta$, and $w(g'(b))=0$.
Thus $D/N(b)$ is immediate algebraic.

Write $b=[b_i]$ and set $N_i=N(b_i)$. The field $N(b)$ lies in
$\prod_{\UU}N_i$, so \eqref{eq:descent} applies. By \L o\'s's
theorem, on a common set in $\UU$ the $t_j$ and the chosen
denominators have value zero, $b_i$ is integral, $g(b_i)=0$ and
$w_i(g'(b_i))=0$. Intersect this set with the one supplied by
\eqref{eq:descent} and use the intersection in both remaining cases.

\medskip
\noindent\textbf{Case 2.} Assume that $r>0$.
Put $M_i=K(t,x_1,\ldots,x_{r-1},b_i)$. Since $g$ has coefficients
in $K(t)$, the field $M_i$ is algebraic over
$K(t,x_1,\ldots,x_{r-1})$. Hence $\trdeg_K M_i=d-1$, and $x_r$
is transcendental over $M_i$. The residue of $N_i=M_i(x_r)$ has
transcendence degree $d$ by \eqref{eq:descent}, whereas that of $M_i$
has transcendence degree at most $d-1$. Ohm's theorem
\cite{Ohm83} again contradicts the choice of $w_i$.

\medskip
\noindent\textbf{Case 3.} Assume that $r=0$.
Here $s=d$, $wF=\Gamma$ and $N=K(t)$. For any index at which the
$t_j$ are units with algebraically independent residues over $k$,
the restriction of $w_i$ to $N$ is the same Gauss valuation by
\eqref{eq:independence}. This valuation has at most $[F:N]$
extensions to $F$ \cite[Theorem~3.3.4]{EP05}. Since the valuation
rings are distinct, we can discard these finitely many indices.

Fix a remaining index in the chosen set. Some $\res_i(t_j)$ is
algebraic over the field generated over $k$ by the other residues.
Put $z=t_j$ and $M=K(t_l\mid l\ne j)$. The coefficients of the
reduction of $g$ lie in $k(\res_i(t_1),\ldots,\res_i(t_d))$,
because the lifted denominators remain units. Thus
$\beta_i=\res_i(b_i)$ is algebraic over $Mw_i$. Lift its monic
minimal polynomial over $Mw_i$ to $\OO_M[Y]$ and use Hensel's
lemma \cite[Theorem~4.1.3(4)]{EP05} in $H_i$ to obtain $b'_i$
algebraic over $M$ with residue $\beta_i$.

Let $R$ be the henselization of $M(b'_i)(z)$ inside $H_i$. It
contains $N$ and the integral coefficients of $g$. The element
$b'_i$ gives a simple residue root for $g$ in $R$, since
$w_i(g'(b_i))=0$. Hensel's lemma in $R$
\cite[Theorem~4.1.3(4)]{EP05} gives a root with residue $\beta_i$,
which equals $b_i$ by uniqueness of the lift of a simple root in
$H_i$. Indeed, dividing $g$ by the linear factor of one
such root leaves a factor taking a unit value at any other lift
of that residue. Hence $N_i\subseteq R$ and $Q_i\subseteq R$.
Now \eqref{eq:descent} gives $F\subseteq R\subseteq H_i$, so
\[
             Fw_i=Rw_i=M(b'_i)(z)w_i .
\]
The field $M(b'_i)$ has transcendence degree $d-1$ over $K$, and
$z$ is transcendental over it. Its residue has transcendence degree
at most $d-1$, so Ohm's theorem \cite{Ohm83} makes $Fw_i$ ruled.
This final contradiction proves finiteness.
\end{proof}

\section{Points on the rational closure}\label{sec:inside}

Assume throughout this section that $\Gamma\ne0$. The necessity
of the ruled-field test rests on the fact that $d$ local coordinates
suffice to encode a ruled residue field of transcendence degree $d$.

\begin{lem}[Local coordinates]\label{lem:chart}
Assume that $d>0$. After permuting the affine coordinates, there
is a smooth $K$-point $P$ of a $d$-dimensional component $Y$ of $Z$
such that for every henselian $E/K$ with $\Gamma_E=\Gamma$ there
is $\alpha\in\Gamma$ with the following property. Every
$c\in E^d$ satisfying $w(c_i-P_i)>2\alpha$ for $1\leq i\leq d$
extends to a point of $Y(E)$.
\end{lem}

\begin{proof}
Each component of $Z$ is the closure of its $K$-points. In fact,
$Z$ has finitely many irreducible components
\cite[Tags~00FN and~00FR]{Stacks}. Since $X(K)$ is dense in $Z$,
the finite union of the closures of their $K$-points is $Z$.
Thus each component lies in one of these closures and must equal it.
Choose a component $Y$ of dimension $d$. Its smooth locus contains
a dense open subset by
\cite[Tags~020I and~056V]{Stacks}. Choose $P\in Y(K)$ there and
off the other components.

Let $f_1,\ldots,f_m$ generate the ideal of $Y$. The cotangent
space at $P$ has dimension $d$, so we can choose $N-d$ of these
equations, say $g_1,\ldots,g_{N-d}$, whose Jacobian in the last
$N-d$ coordinates is invertible at $P$. In the regular local ring
$A=K[x_1,\ldots,x_N]_{\mm_P}$ their independent linear parts
extend to a regular system of parameters. Hence $A/(g)$ is a
regular local domain of dimension $d$
\cite[Theorems~14.2 and~14.3]{Mat86}. Its quotient $\OO_{Y,P}$
also has dimension $d$ \cite[Tag~00P0]{Stacks}. A nonzero ideal in a local
domain lowers dimension, since every prime containing it has
positive height. Thus $I_YA=(g)A$. Clearing the finitely many
denominators gives $h\in K[x]$ with $h(P)\ne0$ and $hf_l\in(g)$
for every $l$.

Adjoin the equation $sh(x)-1=0$ to the $g_i$. At
$(P,1/h(P))$ the Jacobian in $(x_{d+1},\ldots,x_N,s)$ is block
lower triangular with the chosen minor and $h(P)$ on its diagonal.
Apply the henselian implicit function theorem
\cite[Theorem~2.4]{Ng23} in $E$ to this system. It gives the
stated $\alpha$. Every resulting solution has $h\ne0$, so all
the $f_l$ vanish there.
\end{proof}

\begin{prop}[Transport of ruled residue fields]\label{prop:transport}
Assume that $d>0$. For every $M(T)$ in condition~\textup{(ii)} of
Theorem~\ref{thm:main} and every label $\chi$ on $M(T)$, there is
$\phi\in X(H(K))$ with $(k_\phi,\chi_\phi)$ isomorphic over $k$ to
$(M(T),\chi)$. Moreover, condition~\textup{(ii)} implies realizability
of every label on every extension of $k$ of transcendence degree
strictly less than $d$.
\end{prop}

\begin{proof}
Lift $L=M(T)$ by Lemma~\ref{lem:lifting} to a henselian $E/K$ of
group $\Gamma$. Choose a transcendence basis
$t_1,\ldots,t_{d-1}$ of $M/k$ and a primitive element $\beta$ of
$M/k(t)$ \cite[Tag~030N]{Stacks}. Let $g_0\in k(t)[Y]$ be its
monic minimal polynomial, taking $\beta=0$ and $g_0=Y$ when
$M=k(t)$. Lift the $t_j$ and
$T$ to units $u_j,\tau$ of $E$. Write the coefficients of $g_0$
over a common polynomial denominator in $t$, and lift the
polynomials coefficientwise to $\OO_K[u]$. The denominator has
nonzero residue. We obtain a monic $g\in K(u)[Y]$ integral for
$w$, reducing to $g_0$. Choose $b\in\OO_E$ with $g(b)=0$ and
$\bar b=\beta$ by Hensel's lemma \cite[Theorem~4.1.3(4)]{EP05}.

Take $c\in K^\times$ with $v(c)>0$ and put
\[
       y=(u_1,\ldots,u_{d-1},b+c\tau),\qquad K_1=K(y).
\]
The residue field of $K_1$ contains $k(t,\beta)=M$. All coefficients
in the Taylor expansion of $g$ at $b$ are integral, so
\[
 \frac{g(y_d)}{c}
    =\tau g'(b)+c\tau^2
       \sum_{j\geq2}g^{[j]}(b)(c\tau)^{j-2},
 \qquad
 \res_E\left(\frac{g(y_d)}{c}\right)=Tg_0'(\beta),
\]
where $g^{[j]}(b)$ is the coefficient of $Z^j$ in $g(b+Z)$.
The expression on the left belongs to $K_1$, and
$g_0'(\beta)\in M^\times$. Thus $K_1w=M(T)$. This calculation
also applies for $d=1$, with the tuple $u$ empty.

Take $\alpha$ from Lemma~\ref{lem:chart} for $E$. Since $\Gamma$
is nontrivial, choose $\delta\in K^\times$ with $v(\delta)>2\alpha$.
The $y_i$ are integral, so the chart gives $a\in Y(E)$ with
$a_i=P_i+\delta y_i$ for $i\leq d$. Now
$K_1\subseteq K(a)\subseteq E$, whence $wK(a)=\Gamma$ and
$K(a)w=L$. Compose evaluation at $a$ with the morphism of
Lemma~\ref{lem:normalization} for $\chi$ on this residue field.
Its kernel is the ideal of the locus of $a$, and uniqueness in
that lemma identifies its residue label with $\chi$.

For the last assertion, realizability of a label is equivalent to
realizability of its restrictions to all finitely generated
subextensions. One direction is restriction. For the converse,
take the elementary diagram of $k$, the field diagram of the
extension $L$ with constants $c_r$ for $r\in L$, and the sentences
$\exists z\,(z\ne0\ \wedge\ c_r=az^n)$ for the prescribed nonzero
classes $\chi(r)_n=[a]_n$. Every finite subset is witnessed by
a realization on a finitely generated subextension. Compactness
\cite[Theorem~2.1.4]{Mar02} gives the required embedding of $L$.

If a label of transcendence degree less than $d$ fails to be
realizable, its restriction to some finitely generated $L_0/k$
already fails. With $q=d-\trdeg_k L_0>0$, extend this restriction
to $L_0(U_1,\ldots,U_q)$ by Lemma~\ref{lem:spreading}. A realization
would restrict to the original label on $L_0$. Taking $U_q$ as
the last rational variable contradicts (ii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} for the ordinary comparison]
A failure of (i) gives a point outside the rational closure by
Proposition~\ref{prop:outside}, which cannot belong to $\im\Xi_K$.
If (ii) fails, Proposition~\ref{prop:transport} gives a point
carrying the nonrealizable label. If (iii) fails, choose the
corresponding component $Y$, valuation $w$ and label $\chi$ on
$K(Y)w$. Composing $K[X]\to K(Y)$ with \eqref{eq:normalization}
gives a point with kernel the ideal of $Y$, valuation $w$ and
label $\chi$. Proposition~\ref{prop:realization} excludes the
points in the last two cases from $\im\Xi_K$.

Conversely, assume (i)--(iii) and let $\phi\in X(H(K))$. By
Proposition~\ref{prop:outside} the integral locus
$V=V(\pp_\phi)$ lies in $Z$. If $Z$ is empty this is impossible.
If $d=0$ and $Z$ is nonempty, it is the finite set $X(K)$.
Thus $V$ is a single $K$-point and $\phi$ is evaluation there
followed by $\rho$.

Let $d>0$. By \eqref{eq:independence} and
\cite[Tag~00P0]{Stacks},
\[
         s=\trdeg_k k_\phi\leq\trdeg_K K(V)=\dim V\leq d .
\]
If $s<d$, Proposition~\ref{prop:transport} gives realizability.
If $s=d$, then $V$ is a $d$-dimensional component of $Z$.
Equality in the valuation inequality gives finite generation of
$k_\phi/k$ by \cite[Corollary~2.3]{Kuh14}. Equivalently, lifts of a
residue transcendence basis give a rational subfield over which
$K(V)$ is finite, and the fundamental inequality bounds the
remaining residue degree.

A nonruled $k_\phi$ belongs to $\mathcal E$, so (iii) applies.
If $k_\phi=C(T)$ is ruled, then $C$ is finitely generated over $k$.
In fact, write finitely many generators of $k_\phi/k$ as rational
functions in $T$ and let $C_0$ be generated by their coefficients
over $k$. Then $C_0(T)=C(T)$. For $a\in C$, write $a=p(T)/q(T)$
with $p,q\in C_0[T]$, $q\ne0$. Comparing coefficients in $p=aq$
gives $a=p_j/q_j$ for any $q_j\ne0$. Hence $C=C_0$ and
$\trdeg_k C=d-1$. Condition~(ii) applies. In every case
Proposition~\ref{prop:realization} gives $\phi\in\im\Xi_K$.
\end{proof}

If $K(Y)=M(z)$ with $K\subseteq M$ and $z$ transcendental over $M$,
then $\trdeg_k Mw\leq d-1$ for every valuation contributing a
residue of transcendence degree $d$. Ohm's theorem \cite{Ohm83}
makes that residue ruled. Such a component contributes no field
to $\mathcal E$. This applies in particular to components birational
to a product with an affine line.

\section{Definable types and the trivial valuation}\label{sec:definable}

For the definable comparison assume that $K$ is bounded Macintyre.
By \cite[Proposition~5.2]{CKVY26}, field quantifiers eliminate
relative to the value group after naming constants. Each individual
formula involves only finitely many of the named parameters.
Formulas in field variables $x,y$ and group variables $\eta$ are
Boolean combinations of
\begin{equation}\label{eq:qe}
 Q(x,y)=0,\qquad P_n(Q(x,y)),\qquad
 \theta\bigl(v(Q_1(x,y)),\ldots,v(Q_l(x,y)),\eta\bigr),
\end{equation}
where the $Q_i,Q$ are polynomials and $\theta$ is an ordered-group
formula with infinity. The residue field is fully stably embedded
in its field language by the same proposition.

For $q\in S_X^w(K)$ the values and power classes in
\eqref{eq:comparison} determine every instance of
\eqref{eq:qe} over $K$. Hence $\Xi_K$ is injective. The restriction
of a global $K$-definable type orthogonal to the group is weakly
orthogonal. In fact its realized pushforward by a $K$-definable
value map is fixed over $K$, so lies in the value sort of $K$.
Apply this to values of rational functions on their domains.
Conversely, a $K$-definable $q\in S_X^w(K)$ has its global
$K$-definable extension in $\widehat X_T(K)$ by
\cite[Lemma~5.5 and Remark~5.11]{CKVY26}. Thus
\begin{equation}\label{eq:theta-image}
 \im\Theta_K=\{\Xi_K(q)\mid q\in S_X^w(K)
                            \text{ is definable over }K\}.
\end{equation}
In particular a nondefinable $q$ cannot be replaced by another
type with the same hyperfield point.

\begin{lem}[Separated bases]\label{lem:separated}
If $K$ is maximally complete and $wF=\Gamma$ for an extension
$(F,w)/K$, then every finite-dimensional $K$-subspace of $F$
has a basis $e_1,\ldots,e_m$ of units satisfying
\[
              w\left(\sum_i a_i e_i\right)=\min_i v(a_i)
                       \qquad(a_i\in K).
\]
A proper immediate extension of $K$ cannot have this property.
\end{lem}

\begin{proof}
A maximally complete field is spherically complete
\cite[pp.~4 and~23]{Kuh14}, so every chain of closed balls with
radii in $\Gamma$ has nonempty intersection. A separated basis can be
normalized to units by scaling over $K$, since $wF=\Gamma$.

Induct on dimension. Let $e_1,\ldots,e_m$ be a normalized separated
basis of $W$ and $f\notin W$. For each attained value $\gamma$ of
$w(f+\sum c_i e_i)$ consider
\[
 B_\gamma=\{c\in K^m\mid w(f+\textstyle\sum c_i e_i)\geq\gamma\}.
\]
For $c^\gamma\in B_\gamma$, separatedness shows that $B_\gamma$
is the product of the balls $v(c_i-c_i^\gamma)\geq\gamma$.
Indeed, subtracting two elements gives these inequalities, and
adding a vector satisfying them preserves membership. The products
are nested, so their coordinate balls are nested. Spherical
completeness gives $c^*$ in all the products. The value of
$e=f+\sum c_i^*e_i$ is therefore maximal among the attained values.

For $u\in W$ with $w(u)\ne w(e)$, the valuation of $e+u$ is the
smaller value. At equality the ultrametric inequality and maximality
give $w(e+u)=w(e)$. Dividing by the coefficient of $e$ when it is
nonzero proves separatedness of the enlarged basis. Rescaling $e$
completes the induction, starting with the empty basis.

In a proper immediate extension take $z\notin K$. A normalized
separated basis $e_1,e_2$ of $K+Kz$ would have nonzero residues
in $k$. Lifting $\bar e_2/\bar e_1$ to $a\in\OO_K^\times$ gives
$w(e_2-ae_1)>0$, contrary to separatedness.
\end{proof}

\begin{prop}[Definability over a maximally complete field]\label{prop:residue-types}
Let $q=\tp(b/K)\in S_X^w(K)$ be realized in $K^*$.
If $q$ is definable over $K$, every finite tuple from the residue
field of $K(b)$ has definable ring type over $k$ in $k_{K^*}$.
The converse holds when $K$ is maximally complete.
\end{prop}

\begin{proof}
Write the entries of a residue tuple $r$ as residues of integral
rational functions in $b$ over $K$. For a ring formula $\psi(z,y)$
the inverse image in $\OO_K^{|y|}$ of the trace
$\{a\in k^{|y|}\mid k_{K^*}\models\psi(r,a)\}$ is given using
these rational functions and reduction of the parameters.
Definability of $q$ makes this inverse image $K$-definable.
Its residue image is definable over $K$ in the interpreted structure,
hence over $k$ in the field language by full stable embeddedness.

Assume now maximal completeness and definability of the indicated
residue types. For a polynomial $Q(x,y)$ over $K$ take the
$K$-span of the coefficients of $Q(b,y)$ as a polynomial in $y$.
If the span is zero there is nothing to test. Otherwise choose a
normalized separated basis $e_i$ by Lemma~\ref{lem:separated}
and write $Q(b,y)=\sum_i e_i Q_i(y)$ with $Q_i\in K[y]$.
The zero set is the common zero set of the $Q_i$, and
$v(Q(b,c))=\min_i v(Q_i(c))$. Both are definable over $K$.

Off the zero set let $j$ be the least index attaining this minimum.
Divide by $Q_j(c)$ to obtain a unit $u$ with
\begin{equation}\label{eq:unit}
          \bar u=\sum_i\bar e_i r_i(c),\qquad
          r_i(c)=\res_K\bigl(Q_i(c)/Q_j(c)\bigr).
\end{equation}
The choice of $j$ and the map $r(c)$ are definable in the
interpreted sorts. Choose representatives $a_l$ of
$K^\times/(K^\times)^n$. On the definable piece where
$Q_j(c)=a_l z^n$ for $z\in K^\times$, the power test for
$Q(b,c)$ fails if $v(a_l)\notin n\Gamma$, since
$\Gamma\cap n\Gamma_{K^*}=n\Gamma$. For each remaining $l$ write
$a_l=d_l^n w_l$ with $d_l\in K^\times$ and $w_l\in\OO_K^\times$.
Then $Q(b,c)=(zd_l)^n w_lu$. By
\cite[Lemma~2.1(1)]{CKVY26} the required test is
\[
          \bar w_l\sum_i\bar e_i r_i(c)\in(k_{K^*}^\times)^n .
\]
The set of tuples in $k^m$ satisfying this test in place of $r(c)$
is $k$-definable by the type of $(\bar e_i)_i$. Pulling it back
by \eqref{eq:unit}, taking the finite union of the pieces and
including the zero set gives a $K$-definition of the power predicate.
The group formulas in \eqref{eq:qe} are handled by the definable
value maps already obtained. This proves definability of $q$.
\end{proof}

\begin{prop}[Equality of the two images]\label{prop:images}
Assume that $\Gamma\ne0$. Then $\im\Theta_K=\im\Xi_K$ if and only
if $d=0$, or $K$ is maximally complete and every complete
$d$-type over $k$ in the ring language is definable over $k$.
\end{prop}

\begin{proof}
We first record the finite-fibre argument for definability.
Let $\tp(s/M)$ be definable over a structure $M$, and assume that
$\chi(s,z)$ over $M$ has only finitely many solutions, including
$r$. For each solution $r'$ with $\tp(s,r'/M)\ne\tp(s,r/M)$
choose a formula over $M$ true of $(s,r)$ and false of $(s,r')$.
Conjoin these formulas with $\chi$ to obtain $\chi_0$. Its solutions
at $s$ give exactly the same joint type over $M$ as $r$. Thus for
each $a$ from $M$,
\[
 \psi(s,r,a)\quad\Longleftrightarrow\quad
        \exists z\,\bigl(\chi_0(s,z)\wedge\psi(s,z,a)\bigr).
\]
Definability of $\tp(s/M)$ defines this trace, proving definability
of $\tp(s,r/M)$. In the field case, if $r$ is algebraic over $k(s)$,
clear denominators in a polynomial for each coordinate of $r$.
Require its vanishing and the nonvanishing of at least one of its
coefficients as a polynomial in that coordinate. The conjunction
has finite fibres at $s$, as required.

If $d=0$, then $X(K)$ is finite, possibly empty. The sentence
listing its points transfers to every elementary extension, so all
types on $X$ over $K$ are realized and definable. Suppose $d>0$
and that the two stated field conditions hold. Let
$q=\tp(b/K)\in S_X^w(K)$. By elementarity $b$ lies in $Z$, so
$\trdeg_K K(b)\leq d$. By \eqref{eq:independence}, any finite
residue tuple $r$ from $K(b)$ has a transcendence basis $s$ over
$k$ among its coordinates of length at most $d$. Padding with
zeros and projecting shows that $\tp(s/k)$ is definable.
The finite-fibre argument gives definability of $\tp(s,r/k)$ and
hence of $\tp(r/k)$. Proposition~\ref{prop:residue-types} and
\eqref{eq:theta-image} give equality of the images.

For necessity assume $d>0$. Suppose first that $K$ is not maximally
complete. Take a maximal immediate extension $\widehat K$.
It is proper, spherically complete and henselian
\cite[pp.~4 and~23]{Kuh14}. Since its group and residue field agree
with those of $K$, it is elementary over $K$ by
\cite[Theorems~1.2 and~1.4]{Kuh14}.

For $z\in\widehat K\setminus K$ there is no best approximation
in $K$. Given $c\in K$, take $a\in K^\times$ with
$v(a)=v(z-c)$ and lift the residue of $(z-c)/a$ to a unit $u$ of
$K$. Then $v(z-c-au)>v(z-c)$. Consequently the closed balls
\[
              B_c=\{y\in K\mid v(y-c)\geq v(z-c)\},
                          \qquad c\in K,
\]
form a chain with empty intersection. The chain assertion follows
from $v(c-c')\geq\min\{v(z-c),v(z-c')\}$. If $y$ belonged to
every ball, choosing $c$ with $v(z-c)>v(z-y)$ would contradict
the ultrametric inequality.

If $\tp(z/K)$ were definable, the relation
$\{(c,\gamma)\in K\times\Gamma\mid v(z-c)=\gamma\}$ would have
a definition over $K$. That definition would give a definable
family of closed balls in $K$ which is nested and has empty
intersection. Both assertions are first-order statements about
the definition. They would hold in $\widehat K$, contradicting
spherical completeness. Thus $\tp(z/K)$ is not definable.

Apply Lemma~\ref{lem:chart} to $\widehat K$. Choose $t\in K^\times$
with $v(t)>2\alpha-v(z)$ and use first coordinates
$(P_1+tz,P_2,\ldots,P_d)$. We obtain $b\in X(\widehat K)$ with
$vK(b)=\Gamma$ and $z=(b_1-P_1)/t$. Definability of $\tp(b/K)$
would give definability of its pushforward $\tp(z/K)$.
By injectivity of $\Xi_K$ and \eqref{eq:theta-image}, the point
$\Xi_K(\tp(b/K))$ is missing from $\im\Theta_K$.

Finally suppose a complete $d$-type over $k$ is not definable.
Realize it by a tuple $r$ in $k'\succcurlyeq k$ and choose a
transcendence basis $s$ of $k(r)/k$ among its coordinates.
The finite-fibre argument shows that $\tp(s/k)$ is not definable.
The tuple is nonempty, since elements algebraic over $k$ in an
elementary extension lie in $k$. Write $s=(s_1,\ldots,s_m)$ with
$1\leq m\leq d$. Lemma~\ref{lem:lifting} gives a henselian $E/K$
with group $\Gamma$ and residue field $k'$. Again $K\preccurlyeq E$
by \cite[Theorems~1.2 and~1.4]{Kuh14}. Lift the $s_i$ to units
$u_i\in E$. With $v(t)>2\alpha$ for the chart in $E$, prescribe
$b_i=P_i+tu_i$ for $i\leq m$ and $b_i=P_i$ for $m<i\leq d$.
The resulting $b\in X(E)$ adds no values, and the residues of
$(b_i-P_i)/t$ include $s$. Proposition~\ref{prop:residue-types}
rules out definability of $\tp(b/K)$. Injectivity and
\eqref{eq:theta-image} again give a point of $\im\Xi_K$ outside
$\im\Theta_K$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Since $\im\Theta_K\subseteq\im\Xi_K$, surjectivity of $\Theta_K$
is equivalent to surjectivity of $\Xi_K$ and equality of the two
images. Apply Proposition~\ref{prop:images} and the ordinary
comparison proved in Section~\ref{sec:inside}.
\end{proof}

\begin{cor}[Affine space]\label{cor:affine}
For $\Gamma\ne0$ and $d\geq1$, the map $\Xi_K$ is surjective on
$\Aff^d_K$ if and only if condition~\textup{(ii)} of
Theorem~\ref{thm:main} holds. For bounded Macintyre $K$, surjectivity
of $\Theta_K$ on $\Aff^d_K$ requires in addition precisely maximal
completeness of $K$ and definability of every complete $d$-type
over $k$.
\end{cor}

\begin{proof}
The rational points are dense since $K$ is infinite. The function
field is $K(x_1,\ldots,x_{d-1})(x_d)$, so there are no nonruled
exceptions by Ohm's theorem \cite{Ohm83}. Apply
Theorem~\ref{thm:main}.
\end{proof}

For the trivial valuation the value coordinate disappears. The
ordinary comparison below again uses only the standing field
hypotheses of Section~\ref{sec:comparison}.

\begin{thm}[Trivial valuation]\label{thm:trivial}
Assume that $\Gamma=0$, so $K=k$. The points of $X(H(K))$ are
in bijection with pairs $(V,\chi)$ consisting of an integral closed
subvariety $V\subseteq X$ and a label on $k(V)$. Such a point lies
in $\im\Xi_K$ exactly when $\chi$ is realizable.

The map $\Xi_K$ is surjective if and only if both conditions hold.
\begin{enumerate}
\item[(i)] For every integral closed $V\subseteq X$ with
$V\not\subseteq Z$, the field $k(V)$ admits no label.
\item[(ii)] For every integral closed $V\subseteq Z$, every label
on $k(V)$ is realizable.
\end{enumerate}
If $\Th(k)$ eliminates quantifiers in $\LM$ after naming finitely
many constants, then $\Theta_K$ is surjective if and only if
$\Xi_K$ is surjective and every complete ring type over $k$
concentrating on $X$ is definable over $k$.
\end{thm}

\begin{proof}
Since $\mm_K=0$ and $\Gamma=0$, forgetting the zero value coordinate
identifies $H_n(K)$ with $G_n(k)$, including the hypersums and
transition maps. Hence $H(K)=G(k)$ and $\rho=\iota_k$.
The valuation of $F_\phi$ is trivial, so its residue field is
$F_\phi=k(V)$ for $V=V(\pp_\phi)$. The label is the extension
$\widehat\phi$ to fractions. Conversely, for the generic coordinate
tuple $\bar x$ of $V$, the map $f\mapsto\chi(f(\bar x))$ has kernel
the ideal of $V$, since nonzero field elements have nonzero images.
These constructions are inverse. Proposition~\ref{prop:realization}
gives the image assertion. Proposition~\ref{prop:outside} excludes
every pair with $V\not\subseteq Z$ from the image. This proves the
two conditions.

Every elementary extension has trivial valuation, so every type on
$X$ adds no values. The value sort consists of $0,\infty$.
Quantifiers over it reduce to finite disjunctions or conjunctions,
and its atomic formulas reduce to zero tests on field terms after
fixing the value parameters. Thus field types and their definability
reduce to $\LM$, equivalently to the ring language since each $P_n$
is ring-definable. Under quantifier elimination the labels determine
the complete type, as $f(b)=0$ is detected by the zero image and
$P_n(f(b))$ by membership of the level-$n$ image in $\{0,[1]_n\}$.
All pushforwards to powers of the finite value sort are realized.
Hence \eqref{eq:theta-image} and injectivity give the asserted
criterion for $\Theta_K$.
\end{proof}

\section*{Acknowledgements}

The main result of this paper was obtained with the assistance of the
Danus system, an automated proof-search and verification system.
AI assistance was also used in preparing the exposition.


\begin{thebibliography}{99}

\bibitem[AM69]{AM69}
M.~F. Atiyah and I.~G. Macdonald,
\emph{Introduction to Commutative Algebra},
Addison-Wesley, Reading, MA, 1969.

\bibitem[BGM23]{BGM23}
K.~J. Becher, P.~Gupta and S.~C. Mishra,
\emph{A ruled residue theorem for function fields of elliptic curves},
\preprintlink{2303.02100v2}.

\bibitem[BK18]{BK18}
J.~Byszewski and E.~Krawczyk,
\emph{Rado's theorem for rings and modules},
\preprintlink{1804.05341v2}.

\bibitem[CKVY26]{CKVY26}
P.~Cubides Kovacsics, M.~Vicar\'ia, and J.~Ye,
\emph{Analytification and tropicalization via hyperfields and
definable types},
\preprintlink{2610.30762v2}.

\bibitem[EP05]{EP05}
A.~J. Engler and A.~Prestel,
\emph{Valued Fields}, Springer Monographs in Mathematics,
Springer-Verlag, Berlin, 2005.

\bibitem[Kuh14]{Kuh14}
F.-V. Kuhlmann,
\emph{The algebra and model theory of tame valued fields},
J. Reine Angew. Math. \textbf{719} (2016), 1--43.
References are to \preprintlink{1304.0194v2}.

\bibitem[Mar02]{Mar02}
D.~Marker,
\emph{Model Theory: An Introduction},
Graduate Texts in Mathematics~217,
Springer-Verlag, New York, 2002.

\bibitem[Mat86]{Mat86}
H.~Matsumura,
\emph{Commutative Ring Theory}, translated by M.~Reid,
Cambridge Studies in Advanced Mathematics~8,
Cambridge University Press, Cambridge, 1986.

\bibitem[Ng23]{Ng23}
G.~Ng,
\emph{Differentially Henselian Fields},
\preprintlink{2312.07456v3}.

\bibitem[Ohm83]{Ohm83}
J.~Ohm,
\emph{The ruled residue theorem for simple transcendental extensions
of valued fields},
Proc. Amer. Math. Soc. \textbf{89} (1983), no.~1, 16--18.

\bibitem[Stacks]{Stacks}
The Stacks Project Authors,
\emph{The Stacks Project},
\url{https://stacks.math.columbia.edu}, 2027.

\end{thebibliography}
\end{document}